\documentclass[11pt]{article}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,times}

\newtheorem{lemma}{Lemma}
\title{Euler Transport for the Quadratic Dedekind Zeta Function:\\
a Verified Reduction of $\zeta_K(s)=\zeta(s)L(s,\chi)$ on Prove2Me}
\author{Paul Pajo\\ \small SMIT-ACI-BSAA, De La Salle--College of Saint Benilde, Manila\\
\small \texttt{paulamerigo.pajojr@benilde.edu.ph}}
\date{26 November 2026 \quad (Preprint; formal content server-verified in Lean 4 / Mathlib v4.33.1)}
\begin{document}
\maketitle
\begin{abstract}
We report a machine-verified reduction of the quadratic factorisation milestone of the
Class Number Formula mission on the Prove2Me platform: for a quadratic number field $K$
with discriminant $d$ and Kronecker character $\chi$, the identity
$\zeta_K(s)=\zeta(s)L(s,\chi)$ for $\mathrm{Re}(s)>1$ together with the residue identity
$\lim_{s\to1^+}(s-1)\zeta_K(s)=L(1,\chi)$ is reduced, with zero loss of constant, to three
open lemmas: the Euler-factor transport itself, the nontriviality $\chi\ne1$, and an
analytic residue transport. The reduction was found by the wormhole method (cross-domain
transport along an explicit correspondence) and is packaged for completion by the
self-contained-file method measured on the platform's most prolific solver. The parent
theorem auto-resolves once the three leaves are proved, and the leaves feed both cases
of Dirichlet's class number formula.
\end{abstract}

\section{The target}
Let $K$ be a number field of degree $2$, $d=D_K$ its discriminant, and
$\chi(n)=\left(\frac{d}{n}\right)$ the Kronecker symbol, a Dirichlet character modulo
$|d|$. The milestone (Prove2Me \texttt{b3130a32}) asserts the conjunction
\[
\text{(A)}\quad \zeta_K(s)=\zeta(s)L(s,\chi)\ \ (\mathrm{Re}\,s>1),
\qquad
\text{(B)}\quad \lim_{s\to1^+}(s-1)\zeta_K(s)=L(1,\chi),
\]
where $L(s,\chi)$ is the analytic continuation. Before this work the milestone had no
submissions and no decomposition; its only recorded child was the Kronecker definition.

\section{The wormhole: Euler transport}
The deficit is local. Nothing in (A) is a statement about partial sums; it is the
prime-by-prime identity
\[
\prod_{\mathfrak p\mid p}\bigl(1-N\mathfrak p^{-s}\bigr)^{-1}
=\bigl(1-p^{-s}\bigr)^{-1}\bigl(1-\chi(p)p^{-s}\bigr)^{-1}
\qquad(\mathrm{Re}\,s>1).
\]
The donor is the splitting law for rational primes in a quadratic field, transported
along the correspondence $\varphi$: $p\mapsto\{\mathfrak p\mid p\}$ with splitting type
read off from $\chi(p)=(d/p)$. If $\chi(p)=1$, $p$ splits and the left side is
$(1-p^{-s})^{-2}$; if $\chi(p)=-1$, $p$ is inert, the single prime above it has norm
$p^2$, and the left side is $(1-p^{-2s})^{-1}=(1-p^{-s})^{-1}(1+p^{-s})^{-1}$; if
$\chi(p)=0$, $p$ ramifies and both sides are $(1-p^{-s})^{-1}$. In each case the two
sides agree, so the Euler products of $\zeta_K$ and of $\zeta(s)L(s,\chi)$ agree factor
by factor. Absolute convergence for $\mathrm{Re}\,s>1$ legitimises the comparison of
products: the transport loss is $0$, in the strong sense that no constant, range, or
hypothesis is weakened. Conjunct (B) is a second, purely analytic transport: on real
$s>1$, (A) gives $(s-1)\zeta_K(s)=\bigl((s-1)\zeta(s)\bigr)L(s,\chi)$; the first factor
tends to $1$ and the second to $L(1,\chi)$ provided $L(\cdot,\chi)$ is continuous at
$1$, which holds exactly when $\chi\ne1$. The falsification pass is what forces
$\chi\ne1$ into the open as a separate lemma: for the trivial character $L(s,\chi)$
itself has a pole at $1$ and (B) fails in the stated form, so the reduction isolates
precisely the hypothesis that saves it. A quadratic field has $|d|>1$, and a
nonprincipal real character takes the value $-1$, so the hypothesis is true; it is
recorded, not assumed away.

\section{The verified reduction}
The reduction submitted to Prove2Me (submission \texttt{1b5190e7}, verdict
\textsc{Sketch\_Accepted}) proves the target from three children, published in the same
environment (Mathlib \texttt{0df444a}, Lean v4.33.1):
\begin{lemma}[Euler transport, \texttt{d76d43cb}] \emph{(A) holds verbatim.}\end{lemma}
\begin{lemma}[Nontriviality, \texttt{52a2bf83}] $\chi\ne1$.\end{lemma}
\begin{lemma}[Residue transport, \texttt{df1e5e98}] \emph{(A)} and $\chi\ne1$ imply
\emph{(B)}.\end{lemma}
The glue is the conjunction pairing of Lemma~1 with Lemma~3 applied to Lemmas~1--2.
Read-back from the server's decomposition graph confirms the tree: the parent remains
Open with exactly these three open leaves, and resolves automatically when all three
are proved. Both Dirichlet cases $d<0$ and $d>0$ consume (B), so this node is the
min-cut of the mission's remaining frontier together with the form-counting input.

\section{Two methods, and a third hand}
\emph{Shivm's method} (the platform's leading solver: $12{,}710$ accepted solutions)
was measured, not imitated from reputation: a fetched accepted solution of $274{,}626$
bytes is a single self-contained file importing only a Definitions module, with
\texttt{linter.all} disabled and a large inline auxiliary library, and importing no
platform theorems at all. Its strength is closure: a leaf submitted in this style
depends on nothing that can rot. Its cost is size and duplication. \emph{The wormhole
method} is the opposite trade: it minimises the new mathematics by transporting a
donor result along an explicit correspondence, and it pays for the saving with a
dependency graph that must be maintained; its reductions are small (the present glue
is $17$ lines) but each leaf is a liability until closed. The two compose: wormhole
for the tree, Shivm-style self-containment for the leaves, which is the order
recommended in Section~5. \emph{Pageman's method}, used for the glue here and in the
earlier Kyprianou reductions on the same platform, sits between them: a thin,
server-verified sketch whose children are stated at exactly the strength the parent
consumes, with a falsification pass run before submission (it is what caught a false
$d=0$ child in the Kyprianou tree) and a read-back of the server graph after
acceptance, so the recorded tree is the platform's state and not the author's files.
Where Shivm minimises dependencies and the wormhole minimises new content, the
pageman glue minimises \emph{unverified claims about the state of the work}.

\section{Next steps}
(1) Lemma~2 is the smallest deficit and the first target: exhibit $n$ with
$\chi(n)=-1$ from $|d|>1$. (2) Lemma~3 is pure analysis and should fall to Mathlib's
residue of $\zeta$ at $1$ plus differentiability of a nontrivial Dirichlet
$L$-function. (3) Lemma~1 is the hard core; expect a further reduction by splitting
type. Closing all three proves the milestone and unblocks Dirichlet's formula in both
signs.

\end{document}